\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,microtype,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Two quadratic atoms over finite fields}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Two Quadratic Atoms Suffice for First-Order Sentences over Finite Fields},
  pdfkeywords={finite fields, first-order logic, quadratic equations, spectra, extension preservation}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{example}[theorem]{Example}
\newcommand{\F}{\mathbb F}
\newcommand{\QQ}{\mathbb Q}

\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\spn}{\operatorname{span}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\allowdisplaybreaks[2]
\begin{document}
\title{Two Quadratic Atoms Suffice for First-Order\\[2pt] Sentences over Finite Fields}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
Every first-order sentence in the language of rings has the same
finite-field spectrum as a sentence with just two quadratic atom
occurrences and four alternating quantifier blocks. This uniform bound
is sharp even with unrestricted quantification. The construction uses
a common scalar to check universal conditions and to witness a selected
existential condition. For the lower bound we classify the sets of
extension degrees visible to one quadratic atom over each odd finite
base field. For extension-preserved spectra we obtain sharp purely
existential bounds of two scalar witnesses and two polynomial equations,
or three atoms if every test is univariate. Finally, fix a prime $p$
and put $T_0=1$, $T_{i+1}=p^{T_i}$. We construct sentences with $O_p(k)$
quadratic tests of at most three terms each whose finite-field models are
exactly the fields $\F_{p^h}$ with $h\ge T_k$. We determine the minimum
sum of degrees of existential univariate tests for these thresholds
and characterize equality.
\end{abstract}


\section{Polynomial tests and extension degrees}\label{sec:intro}

Consider the question whether $f(X)=\sum_{j=0}^D f_jX^j\in\Z[X]$ has a
root in a field $K$. One can ask it using just two quadratic equations,
regardless of $D$. Choose $s,v_0,\ldots,v_D$ existentially and require
the following implication for all $w_0,\ldots,w_{D-1},z,r,h$:
\begin{equation}\label{eq:opening}
 z=\sum_{j<D}w_jv_j
 \quad\Longrightarrow\quad
 sz-\sum_{j<D}w_jv_{j+1}+r(v_0-1)+h\sum_{j=0}^D f_jv_j=0 .
\end{equation}
Setting the weights one at a time to $1$ and the rest to $0$ forces
$v_0=1$, $v_{j+1}=sv_j$ and $f(s)=0$. Conversely, $v_j=s^j$ works
at every root. If $f$ is irreducible of degree $D>0$ modulo $p$,
the first extension of $\F_p$ where this sentence holds has degree $D$.
Thus even two tests allow arbitrarily late first truth.

Unless otherwise specified, sentences are in the ring language with
$0,1$ and no parameters. The \emph{spectrum} of $\varphi$ is the set
of prime powers $Q$ for which $\F_Q\models\varphi$. Equivalence means
equality of spectra, including the smallest fields. On a fixed tower
over $\F_q$ we record the set of positive integers $m$ for which
$\F_{q^m}\models\varphi$. Its minimum, if it exists, is the
\emph{first true degree} over $\F_q$.

An atom is one occurrence of $P=0$ with $P$ an integer polynomial
after moving terms to one side. A disequality costs one atom.
We count occurrences in the expanded formula tree, including repeated
tests. A quadratic atom has total degree at most two. Each quantified
variable ranges over one field element. A block may bind many variables.

\paragraph{Results.}
Theorem~\ref{thm:two} extends \eqref{eq:opening} to every first-order
sentence. Distinct root tests may need different witnesses, while
\eqref{eq:opening} checks powers of only one scalar. We give a rule
for selecting that scalar after a universal challenge.
Theorem~\ref{thm:parity} gives the matching obstruction for one atom.
The table records the worst-case bounds, with no restriction on the
number of monomials in an atom.

\begin{center}
\small
\begin{tabular}{@{}llcl@{}}
\toprule
Spectra & Polynomials & Atoms needed & Sufficient prefix\\
\midrule
All & Quadratic & 2 & $\exists\forall\exists\forall$\\
Extension-preserved & Arbitrary & 2 & $\exists$ (two scalars)\\
Extension-preserved & Univariate & 3 & $\exists$ (two scalars)\\
\bottomrule
\end{tabular}
\end{center}
\noindent
The last two minima are for purely existential definitions
(Theorem~\ref{thm:preserve}). The spectrum of $\chi$ in
\eqref{eq:chi} witnesses all three atom bounds and the need for two
existential witnesses. Optimality of the four-block prefix is not claimed.

The next question concerns the cost hidden by a constant atom count.
In Section~\ref{sec:tower} we build short sentences whose first true
degree is an exponential tower, with every larger degree true as well.
Section~\ref{sec:cost} computes the exact total univariate degree
needed to remove universal quantifiers from such a spectrum. It also
bounds the cost of using mixed polynomials of bounded degree.
Section~\ref{sec:imp} interprets these results for first failures of
implications.

\paragraph{Earlier results and the point of comparison.}
Ax's classification~\cite{Ax} supplies the arithmetic reduction to
Boolean combinations of root tests with finitely many exceptions.
It leaves the number and degrees of the polynomials unrestricted.
For systems of polynomial equations modulo primes, van den Dries~\cite{vdD}
obtained a finite intersection of univariate solvability conditions.
J\"arviniemi~\cite{Jar} reduced these to a single congruence. Our fields include all
extensions of each prime field. A condition at a single characteristic
may depend on the extension degree even when it is invisible on all
prime fields. This is why the exceptional characteristics in
Section~\ref{sec:preserve} require a separate construction.

Benedikt and Hrushovski~\cite[Theorem~5.1 and Proposition~5.5]{BH}
use definable spans and reciprocals to construct large independent
sets and prove a nonelementary decision lower bound for finite fields.
Their Theorem~5.7 also gives a nonelementary lower bound for elimination
into positive Boolean combinations of basic formulas over pseudo-finite
fields. The proof of that theorem already uses short formulas with
tower growth. By changing the last step, we prescribe the exact set
of finite extension degrees of a closed ring sentence, including
the first one. Our size lower bound allows arbitrary
Boolean matrices under a purely existential prefix at fixed polynomial
degree. It concerns representations, with no inference about decision
time from the first true degree.

\section{A common multiplier for all the tests}\label{sec:upper}

\begin{theorem}\label{thm:two}
Every ring sentence is equivalent over finite fields to one of the form
\[
  \exists\mathbf a\ \forall\mathbf b\ \exists\mathbf c\ \forall\mathbf w
  \quad(P=0\ \Longrightarrow\ Q=0)
\]
with $P,Q$ of total degree at most two over $\Z$. The dual prefix
with matrix $P=0\land Q\ne0$ also suffices.
\end{theorem}

\subsection{The input from arithmetic}
By Ax~\cite[Theorem~11]{Ax}, on finite fields a sentence agrees
with a Boolean combination of univariate integer polynomial root
conditions apart from finitely many field sizes. Each exception can be
included explicitly. For a prime $p$ and $h\ge1$, the following
condition picks out exactly $\F_{p^h}$:
\[
 p=0\quad\land\quad \forall t\ (t^{p^h}=t)
 \quad\land\quad
 \bigwedge_{\substack{d\mid h\\d<h}}\exists u\ (u^{p^d}\ne u).
\]
Indeed, in characteristic $p$ the universal condition says
that the extension degree divides $h$. Pushing negations to the
leaves now gives a binary tree of conjunctions and disjunctions
whose leaves are
\begin{equation}\label{eq:leaves}
 \exists u\, E_i(u) \quad(i\in I),\qquad
 \forall t\, U_j(t) \quad(j\in J).
\end{equation}
Here each predicate is one univariate equality or disequality.
Constants can be viewed as polynomials with a dummy argument.
Only this first reduction uses the classification of finite fields
by first-order sentences. Given such a tree, the construction below works over any field.
Leaf indices refer to occurrences, so identical tests in different
parts of the tree may receive different weights.

\subsection{Packing equations}
\begin{lemma}\label{lem:pack}
Let $s$ be one of the scalar variables already chosen. Let $L_\nu,R_\nu$
and $A_\ell$ be affine forms in the chosen variables and $C$ a polynomial
of degree at most two in them. The simultaneous requirements
\[
 s L_\nu=R_\nu\quad(\text{all }\nu),\qquad
 A_\ell=0\quad(\text{all }\ell),\qquad C=0
\]
are equivalent to the universally quantified implication
\begin{equation}\label{eq:pack}
 \forall\mathbf w,z,\mathbf h\quad
 \left(z=\sum_\nu w_\nu L_\nu
 \quad\Longrightarrow\quad
 sz-\sum_\nu w_\nu R_\nu+\sum_\ell h_\ell A_\ell+C=0\right).
\end{equation}
Both atoms are quadratic.
\end{lemma}
\begin{proof}
For each choice of weights the premise fixes exactly one $z$.
After substitution, the conclusion is affine in the weights.
Testing zero and every coordinate vector gives exactly the stated
requirements. The converse follows by substitution.
\end{proof}

\paragraph{Activating a literal.}
Given a scalar $c$, we want a constraint that is feasible precisely
when $c=0$ or a specified literal holds at $s$. For
$f(X)=\sum_{j=0}^D f_jX^j$ introduce fresh existential variables
$v_0,\ldots,v_D$ with $s v_j=v_{j+1}$ for $j<D$. Use the following
affine conditions:
\[
\begin{array}{c|cc}
 \text{literal} & \text{initial condition} & \text{final condition}\\ \hline
 f(s)=0 & v_0=c & \sum_j f_jv_j=0\\
 f(s)\ne0 & v_0\ \text{free} & \sum_j f_jv_j=c .
\end{array}
\]
Indeed $v_j=s^jv_0$. Zero coordinates work at $c=0$. For $c\ne0$
the second row requires $v_0 f(s)=c$, solvable exactly when $f(s)\ne0$.
This also covers constant polynomials. To activate a disjunction at
weight $c$, split it as $c=c'+c''$ and activate its two terms at
$c',c''$. At least one term is active when $c\ne0$, and any true term
can take the entire weight. For a conjunction use $c$ for both terms.

\subsection{Choosing the scalar}
\begin{proof}[Proof of Theorem~\ref{thm:two}]
In the outer existential block give each node of the Boolean tree a
field element as weight. Require the root weight to be $1$. At a
conjunction both children inherit the parent weight, and at a
disjunction their weights sum to it. Write $a_i$ and $\alpha_j$ for
the two types of leaf weights in \eqref{eq:leaves}. These affine rules
admit weights with every nonzero leaf true exactly when the tree is
true. To see this, propagate a unit down a true subtree, giving
zero to unused branches. In the reverse direction induct upwards
from the leaves with nonzero weights.

For the existential leaves put
\[
 H_i(s)= E_i(s)\lor E_i(0).
\]
The original leaf holds if and only if $H_i$ holds at some
\emph{nonzero} $s$. In particular a zero witness permits the choice
$s=1$. The second block universally chooses $t$ and a vector
$(b_i)_{i\in I}$. The third block chooses $s,d$, a vector
$(c_i)_{i\in I}$, and all auxiliary variables needed for activation.
Impose
\begin{equation}\label{eq:key}
        sd=s-t,\qquad
        C=s-t-\sum_{i\in I} b_i(c_i-a_i)=0 ,
\end{equation}
and activate $U_j(s)$ at weight $\alpha_j$ and $H_i(s)$ at weight
$c_i$. The first equation has the form $sL=R$ with $L=d$ and $R=s-t$.
The second supplies the polynomial $C$ of Lemma~\ref{lem:pack}.
All other constraints, including the outer tree rules, are affine or
recurrences with the same multiplier $s$. Thus the fourth block
and the two atoms are exactly \eqref{eq:pack}. In particular the
tree equations cost no separate atoms. They can be checked at the
end because their variables were fixed before the challenge and all
remaining quantifier domains are nonempty.

Suppose first that the tree is true, and fix consistent weights
activating only true leaves. Given the challenge, let
$R=\sum_i b_i a_i$. If $R=0$, use $s=t$, $d=0$, and all $c_i=0$.
If $R\ne0$, choose an index $i$ with $b_i a_i\ne0$. Use a nonzero
$s$ satisfying $H_i(s)$, and put
\[
 d=(s-t)/s,\qquad c_i=(s-t+R)/b_i,\qquad c_l=0\quad(l\ne i).
\]
In the second case $\sum_l b_l(c_l-a_l)=b_ic_i-R=s-t$.
Thus both choices solve \eqref{eq:key}. All active universal leaves hold
at the chosen $s$, and the requested activations are feasible.
Division is used only in this proof of existence.

Conversely, fix winning outer weights. Taking all $b_i=0$ forces
$s=t$ for every $t$, proving all universal leaves with
$\alpha_j\ne0$. For each $i$ with $a_i\ne0$, challenge with
$\mathbf b$ the $i$th unit vector and $t=a_i$. The second equation
gives $s=c_i$ and the first rules out $s=0$. Thus $H_i(s)$ holds,
which proves the existential leaf. The tree rules now prove the
original sentence. Empty index sets need no special choices.
Applying the result to the complement and negating gives the dual form.
\end{proof}

\paragraph{Why both safeguards matter.}
With a single existential leaf of weight $1$, take $b=t=1$.
Then $s=c\ne0$, so omitting the alternative $E(0)$ would reject
the true sentence $\exists u\,(u=0)$. If we instead drop $sd=s-t$,
even a false existential leaf passes every challenge by taking $c=0$
and $s=t-b$. These examples also work over $\F_2$.

\paragraph{Length of the construction.}
After the arithmetic reduction, the number of scalar variables and
term occurrences is linear in the size of the tree plus the dense
coefficient lists, counting indices and coefficients at unit cost.
Each tree edge contributes a bounded number of terms, and each
power step contributes one recurrence. The proof does not distribute
conjunction over disjunction. This estimate is relative to the tree obtained from Ax's theorem.
It gives no bound of the same order in the length of the original
sentence.

\begin{corollary}\label{cor:three}
A conjunction of finitely many conditions $\exists u\,E_i(u)$, each
$E_i$ a Boolean combination of univariate tests on $u$, has a
two-quadratic-atom definition with prefix $\forall\exists\forall$.
\end{corollary}
\begin{proof}
All outer conjunction weights are $1$. After pushing negations down,
use the activation rules recursively inside each $H_i$.
\end{proof}

\section{What one quadratic atom can see}\label{sec:one}

Write $\N=\{1,2,\ldots\}$. We now allow coefficients in a fixed base
field, which makes the obstruction stronger. In odd characteristic
write $[v]$ for the class of $v$ among zero, nonzero squares and
nonsquares, denoted by $0,+,-$.

\begin{theorem}\label{thm:parity}
Let $q$ be odd and let $P$ be a polynomial of total degree at most two
over $\F_q$. Fix a quantifier prefix binding all its variables and a set
$S\subseteq\{0,+,-\}$. The truth of the prefixed condition $[P]\in S$
over $\F_{q^m}$ depends only on the parity of $m$ among the degrees
with $q^m\ge5$. This includes every sentence with just one quadratic
atom and an arbitrary quantifier prefix.
\end{theorem}
\begin{proof}
Put $K=\F_{q^m}$, $Q=|K|$. Fix the parity. Every base-field scalar has
a class in $K$ fixed by that parity, since $(q^m-1)/(q-1)$ has the parity of $m$.
We induct on the number of variables, the constant case following at
once. Empty and full $S$ are immediate. For a nonempty proper $S$,
write the polynomial in its innermost variable $x$ as
\[
                 ax^2+Bx+C ,
\]
where $a$ belongs to the base field, $B$ is affine and $C$ is quadratic
in the earlier variables.

\emph{Case $a\ne0$.} Completing the square gives $aX^2+D$ with
$D=C-B^2/(4a)$. If $D=0$, the attained classes are $0$ and $[a]$.
Otherwise zero is attained precisely when $-D/a$ is a square, and both
nonzero classes occur. Indeed, for $\delta=D/a\ne0$ the equation
$Y^2-X^2=\delta$ has $Q-1$ solutions, by factoring the difference of
squares. If $z\in\{0,2\}$ counts the zeros of $X^2+\delta$, then the
numbers of $X$ giving nonzero squares and nonsquares respectively are
\[
            (Q-1-z)/2,\qquad (Q+1-z)/2 .
\]
Both are positive, and multiplying by $a$ merely permutes the classes.
For an existential quantifier the attained set must meet $S$, and for
a universal one it must lie in $S$. Either test is therefore a new
class condition on $D$, with the same choice of classes for all $m$
of the fixed parity. Since $a$ is a nonzero base-field constant, $D$ still has degree
at most two over the base field.

\emph{Case $a=0$.} For $B\ne0$ the affine map in $x$ is surjective.
For $B=0$ its only value is $C$. Thus existential and universal
quantification in $x$ give, respectively,
\begin{equation}\label{eq:guard}
           B\ne0\ \lor\ [C]\in S,\qquad
           B=0\ \land\ [C]\in S .
\end{equation}
A constant $B$ is immediate. Otherwise take the last earlier variable
$y$ with nonzero coefficient in $B$. Writing $B=by+B_0$ with $b\in\F_q^\times$, the unique solution is
$y_0=-B_0/b$. The guard on $B$ is independent
of all variables between $y$ and $x$, so it passes outside their
quantifiers over the nonempty field. In the disjunction
$\exists y$ succeeds automatically and $\forall y$ tests the suffix
only at $y_0$. In the conjunction $\forall y$ fails automatically and
$\exists y$ tests only at $y_0$. Substituting this affine function
into $C$ preserves the coefficient field and degree bound. This
reduces the number of variables and completes the induction.
\end{proof}

\begin{corollary}[The exact possibilities on an odd tower]\label{cor:odd}
With coefficients in $\F_q$ and one quadratic atom, the possible
degree sets are all unions of the following parts:
\[
\begin{array}{c|l}
 q\text{ odd},\ q\ge5 & 2\N,\quad \{m:m\text{ odd}\}\\
 q=3 & \{1\},\quad 2\N,\quad \{m\ge3:m\text{ odd}\}.
\end{array}
\]
Thus there are four possibilities in the first case and eight in the
second. The largest finite first true degrees are $2$ and $3$,
respectively.
\end{corollary}
\begin{proof}
Theorem~\ref{thm:parity} gives the upper bounds. A nonsquare
$a\in\F_q$ gives $2\N$ via $\exists x\,(x^2=a)$. Constant tests give
the empty and full sets. Negation preserves the atom count.

Over $\F_3$ the sentence $\forall x\,\exists y\,(x^2+y^2=1)$
holds. It fails in every larger extension by the count in the proof
above, since $1-x^2$ then attains a nonsquare. This realizes $\{1\}$.
For the last part consider
\begin{equation}\label{eq:exception}
 \exists x\,\forall y\,\exists z\quad x^2+y^2+z^2+1=0 .
\end{equation}
At degree one take $x=1$, reducing the equation to $y^2+z^2=1$.
At even degrees take $x^2=-1$ and $z=xy$.
At odd degrees $m\ge3$, $-1$ is a nonsquare, so $x^2+1\ne0$
for every $x$. There is then a $y$ for which $y^2+x^2+1$ is a
nonzero square. Its negative cannot equal $z^2$. The negation of
\eqref{eq:exception} therefore realizes the odd degrees above one.
Each union of two of the three parts is the complement of the third,
so no extra atom is needed.
\end{proof}

\begin{corollary}\label{cor:sharp}
Two is the least number of quadratic atoms sufficient for all
finite-field spectra of ring sentences.
\end{corollary}
\begin{proof}
Consider
\begin{equation}\label{eq:chi}
 \chi=\exists x,y\ \bigl(5=0\ \land\ x^3+x+1=0\
                               \land\ y^{125}-y\ne0\bigr).
\end{equation}
The cubic takes the values $1,3,1,1,4$ modulo $5$ at $0,1,2,3,4$,
respectively, and is irreducible there. Hence the spectrum is confined
to characteristic $5$, with degree set $3\N\setminus\{3\}$. The cubic
requires $3\mid m$, and the disequality rules out $m\mid3$.
Degrees $3$ and $9$ have the same parity and opposite answers.
Theorem~\ref{thm:parity} excludes one atom, and
Theorem~\ref{thm:two} supplies two.
\end{proof}

\section{Sharp existential bounds under extension preservation}\label{sec:preserve}

A sentence is \emph{extension-preserved} if truth in any finite field
implies truth in every finite extension of that field. Its true
degrees in characteristic $p$ are then upward closed under divisibility.
The equivalence between preservation and existential definability
without resource bounds is known~\cite[Corollary~4.4]{LiA}. We use the
same cyclic subgroup argument and give sharp bounds on scalar witnesses
and polynomial tests.

\begin{theorem}\label{thm:preserve}
For a ring sentence $\theta$ the following conditions are equivalent.
\begin{enumerate}
\item $\theta$ is extension-preserved.
\item On all finite fields it is equivalent to
\begin{equation}\label{eq:univ}
  \exists t,u\quad A_0(t)=0\ \land\ A_1(t)=0\ \land\ G(u)\ne0
\end{equation}
for univariate $A_0,A_1,G\in\Z[T]$.
\item On all finite fields it is equivalent to
$\exists t,u\ (B_0(t)=0\land B_1(t,u)=0)$ with integer polynomials.
\end{enumerate}
Among purely existential prenex definitions valid on all finite
fields, the worst-case minima are two quantified scalars, three
univariate atoms, and two atoms if mixed polynomials are allowed.
Each univariate atom may use its own variable. The first minimum
permits any number of atoms, and the atom minima permit any number
of scalars. All three allow unrestricted degrees and arbitrary
quantifier-free Boolean matrices.
\end{theorem}

\subsection{A root test outside finitely many characteristics}
\begin{lemma}\label{lem:good}
If $\theta$ is extension-preserved, there are a monic polynomial
$F_0\in\Z[T]$ and a finite set of primes $\mathcal B$ such that
outside $\mathcal B$ truth of $\theta$ in every finite field is
equivalent to existence of a root of $F_0$.
\end{lemma}
\begin{proof}
Use the Boolean combination from Ax before correcting the finite
exceptions. Take a common splitting field $L/\QQ$ of the nonconstant
polynomials, using their squarefree parts, and put $\Gamma=\Gal(L/\QQ)$.
Discard finitely many primes to remove the exceptional field sizes,
ramification, drops of degree, changes of constant tests and collisions
of distinct roots under reduction. At each remaining prime $p$, a root
test over $\F_{p^h}$ says that $\sigma_p^h$ fixes a root, where
$\sigma_p$ is a Frobenius element. This follows by reducing the roots
at a prime above $p$, where Frobenius acts by the $p$th power.
Consequently the Boolean combination assigns a truth value to each
cyclic subgroup of $\Gamma$, invariant under conjugation, evaluated
at $\langle\sigma_p^h\rangle$.

The true cyclic subgroups are closed under passage to subgroups.
Indeed, for a true $J$ and $H\le J$, choose a good prime with Frobenius
conjugate to a generator of $J$ by Chebotarev's theorem~\cite{Serre}.
The extension of degree $[J:H]$ realizes $H$ up to conjugacy.
Preservation proves the claim.

For each conjugacy class of inclusion-maximal true cyclic subgroups
$J$, choose an integral primitive element of $L^J$. Its conjugates
are indexed by $\Gamma/J$, and an element fixes a coset if and only
if its cyclic subgroup lies in a conjugate of $J$. Take the product
of the monic minimal polynomials, using $1$ for the empty product.
After excluding the finitely many new bad primes for these reductions,
the product has exactly the required root test.
\end{proof}

\subsection{Restoring every exceptional field}
\begin{lemma}\label{lem:bad}
For each prime $p$, let $U_p=\{h\ge1:\F_{p^h}\models\theta\}$.
Under extension preservation one has
\[
 U_p=U_p^+\setminus E_p,\qquad
 U_p^+=\bigcup_{d\in D_p} d\N ,
\]
where $D_p$ is finite and $E_p$ is a finite subset of $U_p^+$
downward closed for divisibility \emph{within} $U_p^+$.
There exist a monic $f_p\in\F_p[T]$ and $g_p\in\F_p[U]$ such that
$h\in U_p$ precisely when $f_p$ has a root and $g_p$ has a nonroot
in $\F_{p^h}$.
\end{lemma}
\begin{proof}
Factor the root polynomials modulo $p$, treating zero and constant
reductions separately. Each irreducible factor of degree $d$ has a
root precisely at multiples of $d$. Beyond the finite exceptions the
answer thus depends only on $\gcd(h,L_p)$ for a common multiple $L_p$
of the factor degrees, with $L_p=1$ allowed.

Let $D_p$ be the divisors of $L_p$ on which that eventual answer is
true. If $d\in D_p$ and $d\mid d'\mid L_p$, take a sufficiently large
$r$ coprime to $L_p$. Preservation from $dr$ to $d'r$ gives
$d'\in D_p$. Thus $U_p^+$ agrees eventually with $U_p$. Even a small
true $h$ belongs to $U_p^+$, by passing to $hr$ with such an $r$.
The finite difference $E_p=U_p^+\setminus U_p$ is relatively downward
closed by preservation.

For example, $3\N\setminus\{3\}$ has $U_p^+=3\N$ and $E_p=\{3\}$.
The divisor $1$ of $3$ is outside $U_p^+$, illustrating the need for
relative downward closure.

For $f_p$ take a product of one monic irreducible of each degree in
$D_p$, and set
\[
               g_p(U)=\prod_{d\in E_p}(U^{p^d}-U).
\]
Both empty products mean $1$. A nonroot exists if and only if $h$
divides no $d\in E_p$. In fact an element of exact degree $h$ works
in that case, while otherwise an entire factor vanishes on the field.
For $h\in U_p^+$ this is equivalent to $h\notin E_p$.
\end{proof}

\begin{proof}[Proof of the equivalences in Theorem~\ref{thm:preserve}]
Both existential forms are preserved, since embeddings preserve
equations and disequations. Assume preservation. For a monic
$f(T)=\sum_{i=0}^n a_iT^i$ write
\begin{equation}\label{eq:translate}
 L_f(T,V)=\sum_{i=0}^n a_i V^{n-i}(TV-1)^i .
\end{equation}
Only the leading term survives at $V=0$, giving $(-1)^n$. At $V\ne0$ it equals $V^n f(T-1/V)$.
This identity also covers $f=1$.

With $\mathcal B,F_0$ as in Lemma~\ref{lem:good}, put
$P=\prod_{p\in\mathcal B}p$ and $F(T)=L_{F_0}(T,P)$.
Choose $H\in\Z[T]$ reducing to $f_p$ at each $p\in\mathcal B$ by
coefficientwise Chinese remaindering. Put
\[
 A_0=PF,\qquad A_1=FH,\qquad
 P_E=\prod_{\substack{p\in\mathcal B\\E_p\ne\varnothing}}p .
\]
Take $G(0)=P_E$ as an integer. Choose the remaining coefficients of
$G$ so that $G$ reduces to $g_p$ for $p\in\mathcal B$ with
$E_p\ne\varnothing$, and to the constant $P_E$ at the other primes
in $\mathcal B$. The prescribed constant terms agree because the
nonempty products $g_p$ vanish at zero. All lists are finite, so
padding with zero coefficients suffices.

Outside $\mathcal B$ the two equations require exactly $F(t)=0$,
and $u=0$ is available. At $p\in\mathcal B$, $F$ becomes a nonzero
constant and the first equation is void. The second requires
$f_p(t)=0$, while $G$ supplies exactly the nonroot condition of
Lemma~\ref{lem:bad}. This proves \eqref{eq:univ}.

For two equations take $B_0=PF$ and $B_1=F H^*$, where the reduction
of $H^*(T,U)$ at each $p\in\mathcal B$ is
$L_{f_p}(T,g_p(U))$. Formula~\eqref{eq:translate} excludes
$g_p(u)=0$ and otherwise translates the root test. Outside
$\mathcal B$ nothing changes. If $\mathcal B$ is empty one may take
$H=H^*=G=1$.
\end{proof}

\subsection{Why the three minima are necessary}
\begin{proof}[Proof of sharpness in Theorem~\ref{thm:preserve}]
Use $\chi$ from \eqref{eq:chi}, which is extension-preserved.

\emph{One scalar.} Over $\overline{\F}_5$ a Boolean combination of
univariate tests defines a finite or cofinite set. In the finite case
its point-existence degrees form a finite union of $d\N$, using
the degrees of the points. In the cofinite case all sufficiently
large fields meet it. Neither possibility gives $3\N\setminus\{3\}$.
Indeed in a finite union equal to this set every generator would
be $3a$ with $a>1$. Choose a prime $\ell$ larger than every such $a$.
Then $3\ell$ is missed.

\emph{Two univariate atoms.} If both use one variable, or one is an
integer constant, the preceding argument applies. Otherwise choose
a prime different from $5$ preserving the positive degrees of both.
In a sufficiently large common finite extension each polynomial has
a root and a nonroot. Independent variables realize all four truth
vectors. Any Boolean matrix accepting a witness in characteristic
$5$ therefore accepts one in this other characteristic.

\emph{One mixed atom.} A constant polynomial cannot distinguish the
degrees in characteristic $5$. Any nonconstant polynomial remains
nonconstant at some other prime. Over its algebraic closure it has
both a zero and a nonzero value, by specializing all but one variable
while keeping the leading coefficient in that variable nonzero. The two tuples lie in a
common finite extension. Again any accepting truth value is realized
outside characteristic $5$.
\end{proof}

\begin{corollary}\label{cor:presquad}
Extension-preserved sentences admit two quadratic atoms with prefix
$\forall\exists\forall$, or three quadratic atoms with prefix
$\exists\forall$.
\end{corollary}
\begin{proof}
Group the two tests on $t$ in \eqref{eq:univ} and apply
Corollary~\ref{cor:three}. For the second assertion choose $t,u$ and
all activation variables existentially with weights $1$. There are now
two multipliers. Use two premises $z_r=\sum_\nu w_{r\nu}L_{r\nu}$
for $r=1,2$ in \eqref{eq:pack}, conjoined, and sum the two recurrence
expressions in the single conclusion with the affine tests. Independent
weights recover every equation by the same zero and unit evaluations.
\end{proof}

\paragraph{Effectivity.}
Preservation itself is decidable here. Alternate two searches. Enumerate
candidate triples in \eqref{eq:univ}, testing equivalence on all finite
fields by Ax's decision theorem~\cite[Theorem~13]{Ax}. In parallel,
enumerate primes $p$ and positive integers $h,r$ looking for truth in
$\F_{p^h}$ and failure in $\F_{p^{hr}}$. Each individual test terminates.
By Theorem~\ref{thm:preserve} exactly one search succeeds. This gives
no efficiency estimate.

\section{Quadratic sentences with an exact tower threshold}\label{sec:tower}

For a prime $p$ define $T_0=1$ and $T_{i+1}=p^{T_i}$. The following
construction counts all repetitions in the formula tree. In particular,
an abbreviation for a definable set is expanded every time it occurs.

\begin{theorem}\label{thm:tower}
For each fixed prime $p$ and $k\ge1$ there is a ring sentence
$\Xi_{p,k}$ whose finite-field models, up to isomorphism, are exactly
\[
                         \F_{p^h},\qquad h\ge T_k .
\]
It has $O_p(k)$ atom occurrences, all quadratic, $O_p(k)$ quantified
scalars and $O_p(k)$ monomial occurrences. Each atom has at most three monomials.
Its length over a fixed alphabet with binary variable indices is
$O_p(k\log(k+1))$. In particular, on the tower over $q=p^e$ the
first true extension degree is exactly $\ceil{T_k/e}$.
\end{theorem}

The assertion concerns fields. Among all finite commutative rings with
identity, one can separately conjoin the field condition
$0\ne1\land\forall x\,(x=0\lor\exists y\,xy=1)$ without changing
the asymptotic bounds.

\subsection{Spans and reciprocal sets}
Work in $K=\F_{p^h}$ with vector spaces taken over $\F_p$. We first
describe the geometry, then give the syntax that prevents repeated
substitution from increasing the length. The span and reciprocal
operations follow Benedikt and Hrushovski~\cite[Section~5]{BH}.

Write $Z(a,y)$ for $\exists v\,(v^p-v=ay)$. It is equivalent to
$\Tr_{K/\F_p}(ay)=0$. Indeed, the linear map $v\mapsto v^p-v$ has
kernel $\F_p$, and its image lies in the trace kernel, of dimension
$h-1$ by nondegeneracy of the trace pairing~\cite{LN}.
For fixed $p$, existentially quantify $v,v_1,\ldots,v_p$ and impose
$v_1=v$, $v_{j+1}=v_jv$ for $1\le j<p$, and $v_p-v=ay$.
This expresses $Z$ using $p+1$ quadratic atoms.
For a unary predicate $S$, define
\begin{align}
 \mathcal L(S)(y)&:\quad
 \forall a\,\bigl((\forall u\,(S(u)\Rightarrow Z(a,u)))
                                      \Rightarrow Z(a,y)\bigr),\label{eq:span}\\
 \mathcal I(S)&:\quad
 \forall x\,\bigl(S(x)\Rightarrow
      \neg\mathcal L(\{u:S(u)\land u\ne x\})(x)\bigr).\label{eq:ind}
\end{align}
By double orthogonality $\mathcal L(S)$ defines $\spn S$, so
$\mathcal I(S)$ asserts independence. These templates use one and two
copies of $S$, respectively.

\begin{lemma}\label{lem:avoid}
For $B\subset K$ of size $l\ge1$, at most
\[
          l+(p^l-1)(l-1)\le l p^l
\]
values of $t$ are poles or make $\{(t-y)^{-1}:y\in B\}$ dependent.
\end{lemma}
\begin{proof}
Exclude the $l$ poles. For each nonzero vector $(c_y)_{y\in B}$
over $\F_p$, a relation implies the vanishing of
\[
              \sum_{y\in B}c_y\prod_{z\in B\setminus\{y\}}(T-z)
\]
at $T=t$. This polynomial has degree at most $l-1$ and is nonzero
by evaluation at any $y$ with $c_y\ne0$. Sum the root bounds.
\end{proof}

\subsection{Attaining the endpoint}
Start with $X_0=\{1\}$. For $1\le i<k$ choose $t_i$ subject to
\begin{equation}\label{eq:growth}
 Y_{i-1}=\spn X_{i-1},\qquad t_i\notin Y_{i-1},\qquad
 X_i=\{(t_i-y)^{-1}:y\in Y_{i-1}\},\qquad \mathcal I(X_i).
\end{equation}
The reciprocal map is injective, so inductively $|X_i|=T_i$.
Set $X=X_{k-1}$, $Y=\spn X$, $d=|X|=T_{k-1}$ and $M=|Y|=p^d=T_k$.

Applied to all $M$ points, the bound $M p^M$ in
Lemma~\ref{lem:avoid} is too large to guarantee a choice at $h=M$.
It gives no obstruction to such a choice either. To obtain a
strict bound, omit the $d$ basis elements from the last reciprocal set.
Use
\[
 B=Y\setminus X,\quad n=|B|=M-d,\quad t_k\notin B,\quad
 A=\{(t_k-y)^{-1}:y\in B\},\quad V=\spn A.
\]
Require $\mathcal I(A)$ and choose a scalar $s$ such that
\begin{equation}\label{eq:fill}
                    su\notin V\qquad (u\in Y\setminus\{0\}).
\end{equation}
Since $Y$ is a subspace, \eqref{eq:fill} makes the linear map
$u\mapsto su+V$ from $Y$ to $K/V$ injective. As $\dim V=n$, we get
$h\ge n+d=M$.

Conversely, suppose $h\ge M$. Each earlier reciprocal step has
$l=T_i\le d$, and
\[
             l+\log_p l\le d+\log_p d<2d\le 2^d\le M .
\]
Hence Lemma~\ref{lem:avoid} permits all the earlier choices.
At the last step $1\le n<M=p^d$, giving
$n p^n<p^{d+n}=p^M$. The lemma supplies $t_k$ as well. For each
$u\in Y\setminus\{0\}$ the forbidden $s$ form $u^{-1}V$, of size $p^n$.
Together they exclude at most $(p^d-1)p^n<p^M$ choices. This proves
existence even at equality.

\begin{example}
For $p=2$, $k=2$, the first reciprocal set has size two, and its
span $Y$ has size four. The final step uses two reciprocals from
$Y\setminus X_1$. Their span has dimension two. A scalar multiple of
$Y$ disjoint from that span except at zero supplies the other two
dimensions. Thus the construction already succeeds in $\F_{16}$.
\end{example}

\subsection{Writing every level with linear total size}
We give the expansion explicitly because writing \eqref{eq:growth}
with a fresh copy of the whole recursion at each level would give a
quadratic size estimate. For a bit $b\in\{0,1\}$ use the template
\begin{equation}\label{eq:switch}
\begin{split}
 D_b(S)(y):\quad \forall a\,\exists u\ \bigl[&
 (b=1\land Z(a,y))\\
 &{}\lor\bigl(S(u)\land
 ((b=0\land u=y)\lor(b=1\land\neg Z(a,u)))\bigr)\bigr].
\end{split}
\end{equation}
At $b=0$ it defines $S$ and at $b=1$ it defines $\spn S$, in both
cases with just one copy of $S$. For $r=k-1$ and a bit vector
$\mathbf b$ of length $r$, write $R_0(x)$ for $x=1$ and recursively
\[
 R_j(\mathbf b,x):\quad
 \exists y\,\bigl[D_{b_j}(R_{j-1})(y)\land
  ((b_j=0\land x=y)\lor(b_j=1\land(t_j-y)x=1))\bigr] .
\]
The preceding predicate uses the same bit vector. A zero bit leaves
the set unchanged. If the vector consists of $i$ initial ones followed
by zeros, $R_r$ thus defines $X_i$.

Quantify $t_1,\ldots,t_k,s$ existentially, before all bit tests.
For $r>0$ universally quantify $\mathbf b$ and guard the following
requirements by legality of the vector. Legality means $b_1=1$,
each coordinate is $0$ or $1$, and no $0$ is followed by $1$.
Set $b_{r+1}=0$ as a literal and
$\mathbf b'=(b_2,\ldots,b_{r+1})$. Require
\[
 \mathcal I(R_r(\mathbf b,\cdot))\quad\land\quad
 \exists w\left[
  \bigwedge_{j=1}^r ((b_j=1\land b_{j+1}=0)\Rightarrow w=t_j)
  \ \land\ \neg\mathcal L(R_r(\mathbf b',\cdot))(w)\right].
\]
At the unique transition position $i$ this checks independence of
$X_i$ and exclusion of $t_i$ from $\spn X_{i-1}$. All choices $1\le i\le r$
are tested with the same parameters. If $r=0$ omit this requirement.

For the final step use $R_r$ with all bits $1$ for $X$, and
\eqref{eq:span} for $Y$ and $V$. The predicate for $A(x)$ is
$\exists y\,(B(y)\land(t_k-y)x=1)$, with $B(y)=Y(y)\land\neg X(y)$.
Conjoin $\neg B(t_k)$, $\mathcal I(A)$ and
\[
 \forall u,v\ \bigl((Y(u)\land u\ne0\land v=su)
                                    \Rightarrow\neg V(v)\bigr).
\]
Using $v$ keeps the arguments of the trace tests scalar variables.
Conjoin also $p=0$ to select the characteristic. Each step of $R_j$ uses $R_{j-1}$ once.
For $r>0$ the bit tests use three copies of $R_r$. The conditions
$\neg B(t_k)$, $\mathcal I(A)$ and the test of \eqref{eq:fill} use
two, four and three copies, respectively. Thus the expansion uses
twelve full recursions, or nine when $r=0$. All other syntax has
size $O_p(k)$. Renaming bound variables apart requires $O_p(k)$
distinct indices, giving the asserted length with binary names. This proves Theorem~\ref{thm:tower}.

\section{The cost of purely existential definitions}\label{sec:cost}

Fix $p$. In this section we measure spectra on the single tower
$(\F_{p^h})_{h\ge1}$, with coefficients in $\F_p$. For a purely
existential sentence the matrix is quantifier-free and may use any
Boolean operations. Its \emph{total degree cost} here is the sum of
the degrees of its atom occurrences. Constants, including zero,
cost zero. Degrees are taken as formal polynomials over $\F_p$.

\subsection{An exact answer for univariate atoms}
\begin{theorem}\label{thm:degree}
Let $E\subset\N$ be a nonempty finite set closed under taking divisors.
In a fixed algebraic closure put
\[
        W_E=\bigcup_{h\in E}\F_{p^h},\qquad
        g_E(T)=\prod_{w\in W_E}(T-w).
\]
The minimum total degree cost of a purely existential definition of
$\N\setminus E$ by univariate atoms is $|W_E|$, even with arbitrarily
many variables. At equality all nonconstant atoms use the same variable,
and the product of their polynomials is a nonzero scalar multiple of
$g_E$. On all extensions the matrix then agrees pointwise with
$g_E(x)\ne0$ in that variable.
\end{theorem}
\begin{proof}
Frobenius permutes $W_E$, so $g_E\in\F_p[T]$. The sentence
$\exists x\ (g_E(x)\ne0)$ fails at every degree in $E$. If $h\notin E$,
an element of degree $h$ is outside $W_E$, since $h$ divides no
member of $E$.

For the converse take a prime $\ell$ larger than every degree of the
atom polynomials and every member of $E$. Choose a satisfying tuple in
$\F_{p^\ell}$. Each coordinate outside $\F_p$ has exact degree $\ell$,
so every nonconstant polynomial tested on it is nonzero. For each
such coordinate $i$ let $Z_i$ be the union in the algebraic closure
of the root sets of its nonconstant atom polynomials.

Fix $h\in E$. If for every such $i$ there were a point of
$\F_{p^h}\setminus Z_i$, use one such point for each coordinate
independently and keep the base-field coordinates. This would
preserve every truth value and give a witness at a false degree.
Thus some $Z_i$ contains the whole field $\F_{p^h}$. Consequently
$W_E$ is covered by the roots of all nonconstant atoms. Their
degree sum is at least $|W_E|$.

At equality all the nonconstant polynomials have simple roots,
their root sets are pairwise disjoint and their union is exactly
$W_E$. The fields for any two false degrees both contain $\F_p$,
so their covering coordinates must coincide. That coordinate
already accounts for all of $W_E$. No nonconstant polynomial can
use a different coordinate. Every root in the union lies in a false
field, so the matrix rejects that input. Away from the roots the truth
vector is constant, and it is accepted since some degree is true.
This proves the pointwise assertion as well.
\end{proof}

For the threshold $h\ge M$, $M\ge2$, the set $W_E$ consists of all
elements of degree less than $M$. Partitioning by exact degree
and using M\"obius inversion gives the minimum
\begin{equation}\label{eq:mobius}
  p^{M-1}\ \le\
  \sum_{i=1}^{M-1}\ \sum_{d\mid i}\mu(i/d)p^d
      \ \le\ \sum_{i=1}^{M-1}p^i .
\end{equation}
For example, at $p=2$, $M=4$, the two maximal false fields have
sizes $4$ and $8$ and intersect in $\F_2$. The minimum is $10$,
attained by the least common multiple of $T^4-T$ and $T^8-T$
used in a disequality. Degree cost need not equal the length of
a sparse encoding with binary exponents.

\subsection{Allowing mixed polynomials}
For comparison we give a short geometric bound independent of the
number of variables. A sharper common interval for simultaneous
patterns is given in~\cite[Lemma~4.1]{LiB}. The following weaker form needs only
linear sections and degree estimates.

\begin{lemma}\label{lem:small}
If a purely existential sentence with $s$ atoms of degrees at most
$D\ge1$ holds somewhere on the tower, its first true degree is at most
\[
           \ell\Delta,\qquad
           \Delta=(D+1)^s,\qquad
           \ell=1+\floor{\log_p\Delta}.
\]
\end{lemma}
\begin{proof}
Fix a realized accepting truth vector. Impose the equations that
hold, and replace each required $f\ne0$ by $yf=1$ with its own fresh
variable. Drop tautological equations. Over $\overline{\F}_p$ this
gives a nonempty affine algebraic set whose geometric irreducible
components have sum of degrees at most $\Delta$, by the affine
B\'ezout inequality~\cite{Heintz}. Indeed, intersect successively
with the hypersurfaces, retaining components contained in a
hypersurface and charging the others at most the degree factor.

Let $X$ be the projective closure of the union of the components
of maximum dimension $r$. It is Frobenius-stable, of degree at most
$\Delta$, and its part at infinity has dimension at most $r-1$.
Choose $r$ hyperplanes over $\F_{p^\ell}$ successively, each
containing no irreducible component of the current section at infinity.
There are at most $\Delta$ such components at each step by the same
degree bound. Containment of even a single specified component
restricts the coefficients to a proper linear subspace over
$\F_{p^\ell}$, since some coordinate form does not vanish identically
there. This remains true when the component is only defined over a
larger field. Each proper subspace contains at most a fraction
$p^{-\ell}$ of the coefficient vectors, and $\Delta<p^\ell$. Use nonzero forms even if the part at infinity is already empty.

The final section of $X$ is nonempty by the projective dimension
theorem. It misses infinity, hence is finite, since a positive-dimensional
projective set meets every hyperplane. It has at most $\Delta$ points
by B\'ezout, also when $r=0$. Frobenius to the power $\ell$ permutes
these points. An orbit of length $b\le\Delta$ supplies an affine
point over $\F_{p^{\ell b}}$. Forget the inverse coordinates.
\end{proof}

\begin{corollary}\label{cor:lower}
Any purely existential presentation of $\Xi_{p,k}$ on its
characteristic-$p$ tower, with $s$ atoms of degrees at most $D\ge1$,
satisfies
\[
                s\log_p(D+1)\ \ge\ \tfrac12 T_{k-1}.
\]
For fixed $D$ there is no elementary bound in the original sentence
length on the required number of existential atoms, even for
extension-preserved quadratic inputs.
\end{corollary}
\begin{proof}
Set $x=\log_p\Delta$. Lemma~\ref{lem:small} implies
$T_k\le (1+\floor{x})p^x\le p^{2x}$, since
$1+\floor{x}\le 2^{\floor{x}}$. Take logarithms.
The input length in Theorem~\ref{thm:tower} is at most
$O_p(k\log(k+1))$, while $T_{k-1}$ eventually exceeds any
fixed-height exponential tower in a polynomial of that length.
\end{proof}

\subsection{Comparison at fixed output degree}
Two consequences of the pattern bounds in~\cite{LiB} make the costs
more explicit. An atom pattern specifies which polynomials vanish.
Any realization of an accepting pattern satisfies the formula. The
number of distinct tests used in those bounds is at most our number
of occurrences.

For $D\ge2$ and $T_k>32$, a realized pattern already has a point
at some degree at most $\max\{32,D^s\}$ by~\cite[Lemma~4.1]{LiB}.
Consequently every such definition of $\Xi_{p,k}$ satisfies the
stronger inequality
\begin{equation}\label{eq:strong}
                      s\log_p D\ \ge\ T_{k-1}.
\end{equation}
For $D=1$ the exact minimum for the threshold $h\ge M$, $M\ge2$,
is
\begin{equation}\label{eq:affine}
                      \frac{p^M-1}{p-1}-1.
\end{equation}
By~\cite[Theorem~3.1]{LiB} each realized affine pattern occurs at degree
$\floor{\log_p((p-1)(s+1)+1)}$. This must be at least $M$ for
an accepting pattern, giving the lower bound. Conversely require
$1,x_1,\ldots,x_{M-1}$ to be linearly independent over $\F_p$.
Use a disequality for each nonconstant affine form up to nonzero
scalar multiple. Of the $(p^M-1)/(p-1)$ projective classes, precisely
one consists of nonzero constants. This yields \eqref{eq:affine},
and the required independent tuple exists exactly for $h\ge M$.

For quadratic output one can use $O_p(M)$ atoms. Choose $x$ and
compute $x_j=x^{p^j}$ for $1\le j<M$ by successive $p$th powers,
sharing intermediate values via quadratic equations. Require
$x_j\ne x$ for every such $j$. An element of degree $h$ works
when $h\ge M$, whereas $x_h=x$ for all $x$ when $h<M$.
This upper bound need not match \eqref{eq:strong}.

Thus even among spectra admitting an affine existential definition,
two input atoms give no bound on the number of existential atoms at
fixed output degree. Apply Theorem~\ref{thm:two} to $\Xi_{p,k}$ and
then restrict to the characteristic-$p$ tower. The short inputs of
Theorem~\ref{thm:tower} and the two-atom inputs are different
presentations. We do not claim that the latter are short.

\Needspace{22\baselineskip}
\section{Failures and reversals of implications}\label{sec:imp}

Let $A(\mathbf x)$ describe admissible tuples in a field and let
$P_i(\mathbf x)$ be a finite list of ring formulas. The failure of
the implication from labels $I$ to label $j$ is the sentence
\[
 \exists\mathbf x\ \left(A(\mathbf x)\land
    \bigwedge_{i\in I}P_i(\mathbf x)\land\neg P_j(\mathbf x)\right).
\]
This is the individual test underlying an implication table as
in~\cite{LiA,LiB}. Theorem~\ref{thm:two} gives two quadratic atoms
for each such test. The bound is per implication, with no claim of a
simultaneous two-atom representation of the whole table. With $A(x)$ given by $x=0$, $I$ empty, and
$P_j(x)$ given by $\neg\Xi_{p,k}$, the first failure over $\F_{p^e}$
occurs at exactly $\ceil{T_k/e}$, and the implication fails thereafter.

Even if one allows only two quantifier blocks, truth may change
repeatedly along a chain of extensions. The following construction
illustrates the difference between first failure and repeated failure.

\begin{proposition}\label{prop:val}
For any prime $p$ and finite $J\subseteq\{0,1,2,\ldots\}$ there
is a sentence with prefix $\exists\forall$ and at most two quadratic
atoms true precisely on the fields $\F_{p^h}$ with $v_2(h)\in J$,
where $v_2$ is the exponent of $2$ in a positive integer.
For $J\ne\varnothing$ it uses $O_p(2^{\max J})$ variables and terms.
\end{proposition}
\begin{proof}
The empty case is constant false. Otherwise take distinct monic
irreducibles $f_j\in\F_p[T]$ of degrees $2^j$ for $j\in J$. In the
residue field of $f_j$ choose $a_j$ so that
$U^2+\epsilon U-a_j$ is irreducible. For odd $p$ take $\epsilon=0$
and a nonsquare. For $p=2$ take $\epsilon=1$ and an element of
absolute trace one. With $f=\prod_j f_j$, choose $a$ of degree below
$\deg f$ reducing to $a_j$ modulo each $f_j$.

In characteristic $p$ the condition is
\[
 \exists t\ \bigl(f(t)=0\land
                      \forall U\ (U^2+\epsilon U-a(t)\ne0)\bigr).
\]
A root of $f_j$ occurs exactly when $2^j\mid h$. At every such root
the specialized quadratic is irreducible over $\F_{p^{2^j}}$, so
remains without a root in $\F_{p^h}$ precisely when $h/2^j$ is odd.

Lift coefficients to integers. Choose $t$ and its proposed powers
as in \eqref{eq:opening}, adding $p=0$ to the affine tests.
In \eqref{eq:pack} replace the concluding equality by a disequality
and take $C=U^2+\epsilon U-\sum_i a^{(i)}v_i$, where $a^{(i)}$
is the coefficient of $T^i$ in $a$. Quantify $U$ with the final
universal block. After substituting for $z$, a nonconstant affine
function of the weights always has a zero. Thus the conclusion holds
for all weights exactly when every recurrence and affine test holds
and $C\ne0$. Both atoms are quadratic, and
$\deg f=\sum_{j\in J}2^j<2^{1+\max J}$ gives the size estimate.
\end{proof}

For example, taking $J=\{0,2,\ldots,2b\}$ alternates truth at every
step along $\F_p,\F_{p^2},\ldots,\F_{p^{2^{2b+1}}}$.
Taking $J=\{0,\ldots,v_2(e)+k-1\}$ for $k\ge1$ and negating gives a
two-atom $\forall\exists$ sentence true on $\F_{q^m}$ exactly for
$2^k\mid m$, since $q=p^e$ and $v_2(em)=v_2(e)+v_2(m)$.

For the opposite order $\exists\forall$, choose in
\eqref{eq:opening} a polynomial irreducible of degree $eL$ modulo $p$.
It has a root over $\F_{q^m}$ if and only if $eL\mid em$, or
equivalently $L\mid m$. Both orders of a single alternation therefore
allow arbitrarily late first truth with two atoms. For a single atom,
Corollary~\ref{cor:odd} bounds the first true degree over every odd
base field regardless of the prefix.

\paragraph{One spectrum, three measurements.}
Consider the implication above with $p=2$ and $k=2$.
Its first failure is at degree $4$. Its failure sentence has a
two-quadratic-atom definition by Theorem~\ref{thm:two}.
On the characteristic-two tower a purely existential definition
by univariate tests has minimum degree sum $10$ by \eqref{eq:mobius}.
A purely existential definition by affine tests has minimum atom
count $14$ by \eqref{eq:affine}. The values $4$, $10$ and $14$ measure extension degree,
polynomial degree sum and affine atom count, respectively. The
two-atom definition can use alternating quantifiers. Its existence
therefore places no comparable bound on either existential cost.
\clearpage

\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.

\begingroup
\setlength{\bibsep}{6pt}

\endgroup
\end{document}